%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{ink}{RGB}{28,62,99}
\definecolor{citegreen}{RGB}{14,91,75}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=citegreen,urlcolor=ink,
 bookmarksnumbered=true,bookmarksopen=false,pdfencoding=auto,
 pdftitle={Equivariant Zeta Orders and the Birch and Swinnerton-Dyer Rank Formula over Finitely Generated Fields},
 pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\cU}{\mathcal U}
\newcommand{\cA}{\mathcal A}
\newcommand{\cX}{\mathcal X}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\cF}{\mathcal F}
\newcommand{\cC}{\mathcal C}
\newcommand{\kb}{\bar k}
\newcommand{\Kb}{\overline K}
\newcommand{\ar}{\mathrm{ar}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\ssm}{\mathrm{ss}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\units}[1]{\Gamma(#1,\OO_{#1}^{\times})}
\newcommand{\euler}[3]{\det(1-#1\,#2\mid #3)^{-1}}

\title{\bfseries\LARGE Equivariant Zeta Orders and the\\
 Birch and Swinnerton-Dyer Rank Formula\\ over Finitely Generated Fields}
\author{Kun He\\[-1pt]\small Renmin University of China\\[-2pt]
  \small\href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}
  \and Wenjie Jian\\[-1pt]\small Beijing Institute of Technology\\[-2pt]
  \small\href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}
\date{\small December 2026}
\begin{document}
\maketitle
\begin{abstract}
Tate's rank conjecture over a finitely generated field uses all closed points of an arithmetic model. We prove that the order of every complex Artin twist on every endomorphism summand of an abelian variety equals the corresponding multiplicity in the Mordell--Weil group. The proof in characteristic zero uses OpenAI's number-field theorems on ranks and Frobenius traces and a dyadic comparison theorem. When the transcendence degree over $\mathbb Q$ is positive, we remove the contribution of the constant trace and identify a weight-zero representation whose fixed vectors account for the remaining rank. Separating its Frobenius polynomial over a fixed coefficient field gives a larger domain of continuation for the quotient and a sharp-cutoff product formula with a prime-square correction. We also compute the order of each finite-group component of the zeta function of a normal arithmetic scheme in terms of units and Weil divisor classes. In positive characteristic the equivariant statements follow from scalar theorems and finite-field cohomology.
\end{abstract}

\input{introduction}
\input{inputs}
\input{rank}
\input{geometry}
\input{frobenius}
\input{products}
\input{zeta}
\input{scalar}
\input{consequences}

\begingroup
\small
\raggedright
\bibliographystyle{alpha}
\bibliography{references}
\endgroup
\end{document}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}

For an elliptic curve over $\Q(u)$, a prime $p$ of good reduction gives a family over an open subset of the affine line over $\F_p$. In Tate's $L$-function, a closed point of degree $f$ on that line contributes its own Euler factor with variable $p^{-fs}$. The predicted point of evaluation is $s=2$. Even for a constant family, replacing the closed points by just the $\F_p$-points changes the Euler product. This distinction matters both for continuation and for truncating the product at the point of evaluation.

Tate introduced these products in his Woods Hole lecture \cite[pp.~15--16]{Tate}. He linked the rank of a Picard variety to two further questions. One asks for the pole order of the degree-two factor in terms of divisors. The other asks for the order of the zeta function of a regular arithmetic scheme one unit to the left of its dimension \cite[pp.~23--24]{Tate}. We study both the rank and the zeta order with symmetries. Throughout, $\ord$ counts zeros positively and poles negatively.

\subsection{Individual ranks}

Let $K$ be a field finitely generated over its prime field. Its arithmetic dimension is
\[
 D=D(K)=
 \begin{cases}
  1+\operatorname{trdeg}_{\Q}K & \text{if }\operatorname{char} K=0,\\
  \operatorname{trdeg}_{\F_p}K & \text{if }\operatorname{char} K=p>0.
 \end{cases}
\]
This is the dimension of an integral model of finite type over $\Z$. Write $A/K$ for an abelian variety and $L/K$ for a finite Galois extension with group $G$. Fix a finite-dimensional complex representation $\tau$ of $G$ and an idempotent
\[
 e\in \End^0_K(A)\otimes_{\Q}\C,\qquad
 \End^0_K(A)=\End_K(A)\otimes_{\Z}\Q .
\]
We use left actions on points and right pullback on cohomology. Choose algebraic representatives of $e$ up to inner conjugacy and of $\tau$ up to isomorphism, as justified in \cref{sec:inputs}. On a regular integral model $\cU$ where $A$ extends to an abelian scheme $\cA$, the cover is finite \'etale and the endomorphisms extend, set
\begin{equation}\label{eq:phitwist}
 \Phi_{e,\tau}(A/K,t)=
 \prod_{y\in|\cU|}
 \euler{q_y^{-t}}{F_y}{H^1(\cA_{\bar y})e\otimes\tau}.
\end{equation}
Here $|Z|$ means the closed points of $Z$, $q_y=\#\kappa(y)$, and $F_y$ is geometric Frobenius. We use \'etale cohomology at an invertible prime with coefficients transported as in \cref{sec:inputs}. The representation $\tau$ is pulled back along the Galois quotient. We suppress the model in the notation when it is fixed.

\begin{theorem}[Rank on one summand]\label{thm:rank}
The product \eqref{eq:phitwist} converges absolutely for $\Rea t>D+1/2$. Its order at $D$ is
\begin{equation}\label{eq:rank}
 \ord_{t=D}\Phi_{e,\tau}(A/K,t)
   =\dim_{\C}\Hom_G\bigl(\tau,e(A(L)\otimes_{\Z}\C)\bigr).
\end{equation}
In characteristic zero it has a single-valued holomorphic continuation to the union of $\Rea t>D$ and a disk about $D$, with no zeros in that half-plane. In characteristic $p$ it is rational in $q^{-t}$ on a model over the full constant field $\F_q$, and rational in $p^{-t}$ in general. The order is independent of the model.
\end{theorem}

When $K$ is a number field this is the rank and local continuation part of OpenAI's theorem \cite[Definition 7.1 and Theorem 7.2]{Twists}, with finitely many factors omitted. For a finite field the assertion is immediate from the sizes of the Frobenius eigenvalues. The distinction between the two continuation statements is necessary. Over $\F_q$, the untwisted function of a nonzero abelian variety has poles on $\Rea t=1/2$ and $D=0$.

Even the ranks over all intermediate fields generally give too few analytic equations for \eqref{eq:rank}. For a cyclic extension of prime degree greater than two, those equations see the sum over the nontrivial characters. In characteristic zero an identity between products alone supplies neither a germ nor its order for any one of the nontrivial factors. We keep a single matrix column in a split group algebra and follow its local polynomials through the proof.

\subsection{Equivariant zeta orders}

Let $\pi:Y\to X$ be a finite dominant map of integral separated schemes of finite type over $\Z$, let $Y$ be normal, and write $d=\dim Y$. A finite group $G$ acts on $Y$ over $X$. On functions, divisor classes and cohomology its left action is $g\mapsto(g^{-1})^*$. For a complex irreducible representation $\rho$ put
\[
 P_x=\C^{\,Y_{\bar x}(\overline{\kappa(x)})},\qquad
 Z_\rho(Y/X,s)=
 \prod_{x\in|X|}\euler{q_x^{-s}}{F_x}{\Hom_G(\rho,P_x)} .
\]
The action on functions is induced by the Galois action on geometric points. This prescribes the ramified factors as well, with no multiplicity from a nonreduced fiber. Write $m_\rho(M)=\dim_\C\Hom_G(\rho,M\otimes_\Z\C)$ for an abelian group with $G$-action, and use the corresponding scalar extension for rational representations.

\begin{theorem}[Equivariant zeta order]\label{thm:zeta}
The product $Z_\rho(Y/X,s)$ converges absolutely for $\Rea s>d$ and extends meromorphically to the union of $\Rea s>d-1$ and a neighborhood of $d-1$. With $\Cl Y$ the Weil divisor class group, we have
\begin{equation}\label{eq:zeta}
 \ord_{s=d-1} Z_\rho(Y/X,s)
     =m_\rho\bigl(\units{Y}\bigr)-m_\rho(\Cl Y).
\end{equation}
Both groups on the right have finite rank. The function depends only on $Y$ with its $G$-action.
\end{theorem}

In particular a normal integral arithmetic scheme $Y$ satisfies
\begin{equation}\label{eq:tate4}
 \ord_{s=d-1}\zeta(Y,s)=\rk\units{Y}-\rk\Cl Y,\qquad
 \zeta(Y,s)=\prod_{y\in|Y|}(1-q_y^{-s})^{-1}.
\end{equation}
For regular $Y$ the class group is $\Pic Y$. This gives Tate's Conjecture~4 in its integral setting, and by addition on pure-dimensional regular schemes. Each component must use its own dimension. For instance, adjoining $\Spec\F_p$ to $\Spec\Z$ as a disjoint component leaves the two ranks unchanged and adds a simple pole at $0$. We give the scalar argument also for nonseparated models in \cref{sec:localization}.

For a smooth projective geometrically connected variety $X_0/K$, write $\Phi_i(X_0/K,t)$ for the product of the inverse characteristic polynomials in degree $i$ on a smooth projective spread with geometrically integral fibers, evaluated at $q_y^{-t}$. Let $\rho_K(X_0)$ be the rank of divisors defined over $K$ modulo numerical equivalence.

\begin{corollary}[Tate's scalar formulas]\label[corollary]{cor:scalar}
There are meromorphic continuations from the right to neighborhoods of the indicated points, with
\begin{equation}\label{eq:scalar}
 -\ord_{D+1}\Phi_2(X_0/K,t)=\rho_K(X_0),\qquad
 \ord_D\Phi_1(X_0/K,t)=\rk\Pic^0_{X_0/K}(K).
\end{equation}
In characteristic zero $\Phi_2$ is meromorphic on $\Rea t>D+1/2$, and $\Phi_1$ has the holomorphy and nonvanishing properties in \cref{thm:rank}. In positive characteristic both functions are rational in $p^{-t}$.
\end{corollary}

The notation $\Pic^0$ in \eqref{eq:scalar} refers to the identity component of the Picard scheme, including when it fails to be smooth. In the terminology of Ertl, Keller and Qin \cite[pp.~2--3]{EKQ}, \eqref{eq:tate4} for regular integral schemes and \eqref{eq:scalar} are respectively (B+S-D+2), (2) for $i=1$, and (B+S-D). Tate's Afterthought~2 explains the relation between the three. The equivariant statement \eqref{eq:zeta} is our formulation.

\subsection{Two ways to see the rank}

Consider first the constant family $A=B_{k(u)}$ over the affine line over a number field $k$. At a good finite place $v$ with norm $q$, there are $q^j$ points over the degree-$j$ extension. In the Euler logarithm, this cancels the shift from $t=1+s$ to $s$ for every $j$. Thus the whole product is $L^S(B/k,s)$, with $S$ the finite set of omitted places. The rank seen here comes from $B(k)$.

For a general family write $m=\operatorname{trdeg}_k K$, with $k$ the full number field of constants. Pass to a Weil restriction $C$ and a projector $a$ to absorb the twist. The normalized trace over a residue field extension of degree $j$ has two contributions bounded by constant multiples of $q^{j/2}$ and $1$, followed by an error $O(q^{-j/2})$. The first term comes from the $K/k$-trace $B$ of $C$. The second has a minus sign and comes from a weight-zero subspace $W$ of the first cohomology of the base with coefficients in the Tate module of the family. We prove that the fixed vectors of $W$ are the rational points modulo trace, with their endomorphism action. The analytic consequence, proved in \cref{sec:rank}, is
\[
 \frac{\Phi_{a,\mathbf 1}(C/K,m+s)}{L^S(B/k,a_B,s)}
  =\zeta_{k,S}(s)^{-r}\exp H(s),\qquad \Rea s>1/2,
\]
where $r$ is the rank on the projected quotient and $H$ is holomorphic. This larger domain concerns the quotient. In \cref{sec:products} we compare the two actual partial products at $s=1$. For the constant elliptic curve of \cref{ex:constant} the analytic quotient is identically one, yet squares of primes contribute a factor of $\sqrt2$ in the limit. The quadratic twist in \cref{ex:quadratic} illustrates the complementary case in which the projected constant part vanishes.

A second proof for $e=1$ uses the involution $[-1]$ on $C$. Its sign representation removes the even cohomology of every fiber. On the divisor side only the algebraically trivial part of the generic Picard group contributes. This recovers each twisted order from \cref{thm:zeta} without the analysis of $W$. We establish the zeta formula independently of the positive-transcendence-degree case of \cref{thm:rank}.

\subsection{Relation to earlier work}

The number-field results used below are theorems of the December 2026 preprints \cite{BSD,Twists}. In particular \cite[Theorem 9.18]{BSD} computes the boundary pole from \emph{semisimplified} invariants. For a weight-one sheaf its open continuation region ends at $\Rea t=D$. Our proof examines the next compactly supported cohomology group to reach the evaluation point. To identify divisors we use dyadic comparison \cite[Theorem 15.3]{ZP} and Lefschetz $(1,1)$. Goel \cite[Theorem A]{GoelMT} gives the dyadic comparison over finitely generated fields. Kosters \cite[Theorem A]{Kosters} states a divisor theorem conditional on the comparison results specified in his \S1.2. Our proofs of the rank and zeta formulas use only the number-field comparison proved in \cite{ZP}.

For curves over a constant field, Kahn \cite[Theorem 1, Definition 7.2 and Question 7.4]{Kahn} separates the trace and Lang--N\'eron factors motivically. His question about a product indexed by closed points of the curve over a number field involves number-field $L$-functions at those points. Our index set consists of closed points of a finite-type $\Z$-model. The geometric comparison in \cref{sec:geometry} is related to the Shioda--Tate decomposition of Hindry, Pacheco and Wazir \cite[Proposition 2.6]{HPW} and the trace sequence of \cite[Lemma 3.10]{EKQ}. We implement it on a smooth open base using the dual abelian scheme and a projector in degree two. This geometric argument and the separation of Frobenius weights are shared with our companion manuscript \emph{The generalized Nagao conjecture and Frobenius averages in fibrations}. We give their full proofs here. No result on prime averages in that work is needed.

In positive characteristic, the divisor theorem \cite[Main Theorem]{TateP} and the comparisons of \cite[Corollaries C and 2.8]{EKQ} give the scalar inputs. Goel \cite[Theorem 1.1(iii)]{GoelP} states the untwisted abelian rank equality in arbitrary transcendence degree. Our argument in \cref{sec:scalar} passes from the scalar equality to individual summands by an equivariant Kummer injection. For zeta functions the corresponding passage uses rationality over character fields and finite quotients.

%% file: inputs.tex
\section{Conventions and inputs}\label{sec:inputs}

\subsection{Coefficients, weights and deletion of closed sets}

For a field $F$ write $G_F$ for its absolute Galois group. We use the covariant Tate module $V_\ell A=T_\ell A\otimes_{\Z_\ell}\Q_\ell$. Thus
\[
 H^1(A_{\bar F},\Q_\ell)=(V_\ell A)^\vee,\qquad
 H^1(A_{\bar F},\Q_\ell(1))=V_\ell A^\vee .
\]
Duals are linear, without conjugation of coefficients. At a good place of norm $q$, arithmetic Frobenius $\sigma$ acts by $q$ on $\Q_\ell(1)$ and geometric Frobenius $F=\sigma^{-1}$ acts by $q^{-1}$. Unless qualified, weights refer to geometric Frobenius. In particular $V_\ell A$ has weight $-1$. Dualizing and inverting Frobenius preserve the multiset of eigenvalues when done together.

By complete reducibility up to isogeny, $\End^0_K(A)$ is semisimple. After splitting it, the ranks of an idempotent in its matrix factors classify it under inner conjugacy. We may therefore use an algebraic representative of $e$, and any two such choices are conjugate over $\overline{\Q}$. Conjugation intertwines the projected spaces on points and on cohomology. Choose a number field $E\subset\C$ containing the coefficients of this representative, a model of each finite-group representation in use, and matrix units in the split group algebras. Choose $E\hookrightarrow\overline{\Q}_\ell$ and let $E_\lambda$ denote the corresponding completion. We freely extend coefficients to $E_\lambda$. To compare absolute values we fix an abstract isomorphism $\overline{\Q}_\ell\simeq\C$ respecting the chosen embeddings of $E$. Use $\ell=2$ for the characteristic-zero comparison, and any $\ell\ne p$ in characteristic $p$. Our good models invert $\ell$. At a missing residue characteristic we may compute a geometric factor by using a different auxiliary prime.

\begin{lemma}[Local polynomials]\label[lemma]{lem:local}
On a good model the inverse local factors in \eqref{eq:phitwist} belong to $\OO_E[T]$ in the variable $T=q_y^{-t}$. Their reciprocal roots have absolute value $q_y^{1/2}$ under every embedding. They are independent of the auxiliary prime. For the multiplicity space of a finite group acting on a smooth projective variety over a finite field, the analogous statement in degree $i$ holds with $q_y^{i/2}$.
\end{lemma}
\begin{proof}
For the unprojected groups use \cite[Th\'eor\`eme 1.6]{WeilI}. We recall the argument after \cite[Corollary 9.5, p.~70]{BSD}. The full characteristic polynomials in distinct degrees are coprime by their different weights. The Chinese remainder theorem gives a rational polynomial in Frobenius projecting onto any specified degree, using the full polynomials even when there are multiple roots. Compose this projector with an endomorphism and a positive power of Frobenius. The cohomological trace formula for correspondences computes the alternating trace by intersection with the diagonal. This gives the trace in the chosen degree, up to its known sign, rationally and independently of $\ell$. In degree one the pullback action extends additively to the endomorphism algebra. For a finite group use the linear combination of inverse pullbacks representing a rank-one matrix idempotent. Since these operators commute with Frobenius, the traces obtained by linearity are its power traces on the image. They determine the polynomial over $E$. Projecting selects a submultiset of integral roots, and tensoring by a finite representation multiplies roots by roots of unity. This proves all assertions.
\end{proof}

On any finite-type $\Z$-scheme $T$ of dimension $b$ one has $\sum_{x\in |T|}q_x^{-u}<\infty$ for real $u>b$. Indeed, stratify by Noether normalization over finite fields and over opens of $\Spec\Z$. A piece finite over affine $h$-space has $O(p^{fh})$ points over $\F_{p^f}$, with a uniform bound on the number of geometric points in a fiber. Sum the resulting geometric series over the residue degrees, and over primes in the horizontal case. A bounded-rank factor of weight $i$ thus has an absolutely convergent Euler logarithm on $\Rea t>b+i/2$. On shrinking a model of dimension $D$ the change has a holomorphic logarithm on
\begin{equation}\label{eq:deletion}
 \Rea t>D-1+i/2.
\end{equation}
Any two spreads agree after restriction to a common dense open. This proves the asserted model independence of the orders once continuation is known. We use the same estimate for Euler products on locally closed strata.

\subsection{Three analytic inputs}

We spell out the consequences of the number-field preprints used below. Let $k$ be a number field, $S$ a finite set of finite places containing those over $\ell$, and $\zeta_{k,S}$ the Dedekind zeta function with these factors omitted. A superscript $S$ always means omission. For a continuous finite-dimensional $E_\lambda$-representation $M$ of $G_k$, unramified outside $S$, put
\[
 L^S_{\ar}(M,u)=\prod_{v\notin S}\euler{q_v^{-u}}{\sigma_v}{M}.
\]
For geometric cohomology we write $L^S(H,u)$ with $F_v$ in place of $\sigma_v$.

\begin{proposition}[Number-field inputs]\label[proposition]{prop:analytic}
Suppose that $\det(T-\sigma_v\mid M)\in\OO_E[T]$ for $v\notin S$ and all roots have absolute value $q_v^b$ in every complex embedding, with $b$ a nonnegative integer. Set $h=\dim (M^{\ssm}(-b))^{G_k}$.
\begin{enumerate}
\item On $\Rea s>1/2$ we have
\begin{equation}\label{eq:analytic}
 L^S_{\ar}(M,b+s)=\zeta_{k,S}(s)^h\exp H_M(s)
\end{equation}
with $H_M$ holomorphic. The continuation has no zeros there and has just the possible pole of order $h$ at $1$.
\item For some $\delta>0$ depending on the fixed data,
\begin{equation}\label{eq:prime}
 \sum_{\substack{v\notin S\\ q_v\le X}}
 \frac{\tr(\sigma_v\mid M)}{q_v^b}\log q_v
 =hX+O(X^{1-\delta}).
\end{equation}
\item For an abelian variety $B/k$ and idempotent $u\in\End_k^0(B)\otimes E$, write $L^S(B/k,u,s)=L^S_{\ar}(u V_\ell B,s)$, with all bad places in $S$. For $h_B=\dim_E u(B(k)\otimes E)$ the quotient
\[
 L^S(B/k,u,s)/(s-1)^{h_B}
\]
is holomorphic and nonvanishing on $\Rea s>1$ and a disk about $1$.
\end{enumerate}
\end{proposition}
\begin{proof}
Part (i) is \cite[Definition 9.1 and Theorem 9.2]{BSD} with trivial twist and arithmetic weight $2b$. In particular the same theorem for the trivial representation gives the required zero-free assertion for $\zeta_{k,S}$. For (ii) apply \cite[Theorem 9.7, (9.2) and p.~71]{BSD} to the trace and take the error parameter smaller than the positive exponent in that theorem. To see the main term, let the joint algebraic group act on $M^{\ssm}$ and the cyclotomic character $\chi$. Averaging over a maximal compact subgroup of $\ker\chi$ gives the dimension of its fixed space. The cocharacter in that proof acts by $z^{2b}$ on $M^{\ssm}$ and by $z^2$ on $\chi$. Thus the fixed space is precisely the $\chi^b$-isotypic space, of dimension $h$.

Part (iii) follows from \cite[Theorem 7.2]{Twists} with trivial twist. Its convention for $H^1e$ agrees with $(eV_\ell B)^\vee$. By \cite[Lemma 7.7 and Proposition 7.9]{Twists} the finitely many factors removed from the full function have reciprocal roots of modulus at most $q_v^{1/2}$ in the variable $q_v^{-s}$, including at bad places. Their removal preserves the assertion. For $u=1$ the same conclusion is part of \cite[Theorem 1.1]{BSD}.
\end{proof}

We also use \cite[Theorem 9.18]{BSD} on normal integral arithmetic models $T$ of dimension $b$. For a lisse $E_\lambda$-sheaf with $\ell$ invertible, inverse Euler polynomials in $\OO_E[T']$ and pure geometric weight $w\ge0$, it gives zero-free meromorphic continuation to $\Rea s>b+w/2-1/2$. For $w=2j$ the pole order at $b+j$ is the dimension of the invariants of the semisimplified generic representation twisted by $j$. We use this for finite-image sheaves in weight zero and for the continuation of the degree-two product. No rank assertion at the excluded boundary for weight one is implicit in this input.

\subsection{The divisor comparison over a number field}\label{sec:comparison}

\begin{lemma}\label[lemma]{lem:divisor}
For a smooth projective variety $P$ over a number field $k$, the representation $H^2(P_{\kb},\Q_2(1))$ is semisimple. For every finite extension $l/k$ its $G_l$-fixed space is the span over $\Q_2$ of the classes of divisors defined over $l$. Geometric disconnectedness is allowed.
\end{lemma}
\begin{proof}
First suppose $P$ geometrically connected. The dyadic comparison identifies the connected algebraic Galois group, with the Tate coordinate included, with the Mumford--Tate group after scalar extension. This follows from \cite[Theorem A]{GoelMT} for the pure motive $H^2(P)(1)$. We detail a direct reduction to \cite[Theorem 15.3]{ZP} so that the comparison needed in the main proofs is confined to a point over a number field.

In dimension at least two, cut down by general hyperplanes over $k$ to a smooth geometrically connected surface $S_0$ (use $P$ itself in dimension two). Choose a smooth geometrically connected very ample section $H\subset S_0$ and put $U_0=S_0\setminus H$. In the Betti, de Rham and dyadic realizations there is an injection
\[
 H^2(P)(1)\longrightarrow H^2(U_0)(1)\oplus\Q(0),
 \qquad x\longmapsto \bigl(x|_{U_0},\deg(x|_{S_0}\cdot H)\bigr).
\]
Indeed weak Lefschetz gives injectivity on restriction to $S_0$. The Gysin sequence gives the line spanned by $[H]$ as the next kernel, and the self-intersection number $H\cdot H$ is positive. These maps respect comparison, filtrations and twists. The smooth affine surface $U_0$ has a smooth compactification with smooth boundary. Its top-degree cohomology with the unit on a point as anchor is a generator in \cite[Definitions 6.4--6.7]{ZP}. The Tate objects are also generators on a point. The injection therefore gives a path-geometric system in the sense of that reference. Adjoin $\Q(1)$, choose the Betti lattice modulo torsion, and after finite extension stabilize its dyadic realization, trivialize the action modulo $4$ and include $\sqrt{-1}$, as on p.~134 of \cite{ZP}. The geometric level on a point is automatic. Theorem 15.3 there identifies the groups at this level. Finite extension leaves the identity component unchanged. For curves and points the twisted group in degree two is trivial as a representation or is zero.

The Hodge structure is polarizable, so the connected group is reductive. Its invariants are the Hodge classes tensored with $\Q_2$, hence the geometric N\'eron--Severi space by Lefschetz $(1,1)$ and invariance of the geometric component group of the Picard scheme under algebraically closed extension. Averaging a splitting over the finite component group gives semisimplicity for the whole representation. The action on the rational geometric divisor classes factors through a finite group. Taking invariants commutes with extending the coefficients. An invariant rational class descends by summing conjugates of a representative over a finite Galois extension and dividing by the degree. This proves the fixed-space assertion, including after finite extension. For several geometric components first separate them over a finite Galois extension and apply the same averaging and descent to the direct sum.
\end{proof}

%% file: rank.tex
\section{From an Artin twist to a relative factor}\label{sec:rank}

\subsection{A single column of the regular representation}

We first make a reduction valid in both characteristics. By additivity on $\tau$ assume it irreducible. Set $C=\Res_{L/K}(A_L)$ and let $g\in G$ act on $C$ by the coefficient automorphism inducing $P\mapsto gP$ on $C(K)=A(L)$. The endomorphisms of $A$ over $K$ act diagonally and commute with this action. Choose a rank-one matrix idempotent $p_\tau$ in the $\tau$-block of $E[G]$ and set $a=ep_\tau$ on $C$.

\begin{lemma}\label[lemma]{lem:column}
With the indicated actions there are isomorphisms of $G_K$-representations
\begin{equation}\label{eq:columns}
 aV_\ell C\simeq eV_\ell A\otimes\tau^\vee,\qquad
 H^1(C_{\Kb})a\simeq H^1(A_{\Kb})e\otimes\tau.
\end{equation}
Moreover
\begin{equation}\label{eq:columnpoints}
 \dim_\C a(C(K)\otimes\C)
   =\dim_\C\Hom_G(\tau,e(A(L)\otimes\C)).
\end{equation}
\end{lemma}
\begin{proof}
This is the first construction of \cite[Proposition 7.9]{Twists}. Index the factors of $C_{\Kb}$ by embeddings $x\in G$ using one fixed embedding of $L$. The action of $\sigma\in G_K$ on the label of a Tate-module vector is $x\mapsto\bar\sigma x$, besides its action on $V_\ell A$. The coefficient automorphism sends $(P_x)_x$ to $(P_{xg})_x$, hence the label of a vector to $xg^{-1}$. For these two commuting left actions the regular module is
\[
 E[G]\simeq\bigoplus_{\pi\in\widehat G}\pi\boxtimes\pi^\vee .
\]
Projecting the second action by $p_\tau$ leaves one copy of $\tau^\vee$ for the first. Dualizing gives the cohomological assertion, with pullback on the right. On points the same idempotent keeps one line in each copy of $\tau$, giving \eqref{eq:columnpoints}. A central idempotent instead would keep $\dim\tau$ lines in each copy.
\end{proof}

After shrinking, the Weil restriction and all the actions spread out, and \eqref{eq:columns} holds on every stalk by the surjection from $G_K$ to the fundamental group of a normal model. Thus we may work with any abelian variety $C/K$ and idempotent $a$ and write $\Phi_a(C,t)$ for its product with trivial twist.

\subsection{The quotient by the trace}

For the rest of \cref{sec:rank,sec:geometry,sec:frob,sec:products} suppose $\operatorname{char}K=0$. Let $k$ be the relative algebraic closure of $\Q$ in $K$, $m=\operatorname{trdeg}_k K$ and $D=m+1$. For $m=0$ the theorem follows from \cref{lem:column} and \cref{prop:analytic}(iii), so take $m\ge1$. The extension $K/k$ is regular. Denote the $K/k$-trace by $B$ with trace map $\iota:B_K\to C$. It is injective here by \cite[Theorem 6.12]{Conrad} and characteristic zero. Functoriality gives an induced projector $a_B$. Use the notation
\[
 V_B=a_BV_2 B,\quad
 r_B=\dim_E a_B(B(k)\otimes E),\quad
 r=\dim_E a\bigl((C(K)/\iota B(k))\otimes E\bigr).
\]
The point groups are finitely generated \cite[Chapter I, Theorem 16.7]{AV}. In particular
\begin{equation}\label{eq:add}
 \dim_E a(C(K)\otimes E)=r_B+r .
\end{equation}

Choose a smooth geometrically integral quasi-projective $k$-variety $U$ with function field $K$, and an abelian scheme $\cC/U$ extending $C$. We may choose $U$ affine. Spread to a smooth model $\cU/\OO_{k,S}$ of relative dimension $m$ with geometrically integral fibers, including the maps and endomorphisms in use. We enlarge $S$ whenever needed for good reduction and cohomological base change. In particular $S$ contains all places over $2$. We use $\cC$ also for its spread. Define on the common domain of absolute convergence
\begin{equation}\label{eq:psi}
 \Psi_a(s)=\frac{\Phi_a(C,m+s)}{L^S(B/k,a_B,s)},\qquad \Rea s>3/2 .
\end{equation}

\begin{theorem}[Trace quotient]\label{thm:relative}
There is a holomorphic function $H_a$ on $\Rea s>1/2$ for which
\begin{equation}\label{eq:relative}
 \Psi_a(s)=\zeta_{k,S}(s)^{-r}\exp H_a(s).
\end{equation}
This gives a holomorphic continuation of $\Psi_a$ to that half-plane with only a possible zero at $1$, of order $r$.
\end{theorem}

\begin{proof}[Proof of \cref{thm:rank} in characteristic zero from \cref{thm:relative}]
Multiply \eqref{eq:relative} by the function in \cref{prop:analytic}(iii) before division by $(s-1)^{r_B}$. The resulting product has order $r+r_B$ at $1$ and is holomorphic and nonvanishing on $\Rea s>1$. Equations \eqref{eq:add} and \eqref{eq:columnpoints} give \eqref{eq:rank} after translation by $m$. By \eqref{eq:deletion} all changes of model multiply the original product by functions admitting a holomorphic logarithm on $\Rea s>1/2$. Finite changes of $S$ on the constant side have this property as well. This proves the continuation and order for every model in the statement.
\end{proof}

\subsection{Two cohomological calculations}

We deduce \cref{thm:relative} from two propositions, proved in the next two sections. Let $\cV=V_2\cC$ be the lisse sheaf of covariant Tate modules with rational coefficients. Write
\[
 V=H^1(U_{\kb},\cV),\qquad \cF=(a\cV)^\vee .
\]
Cohomology without an indicated coefficient extension is dyadic here. For a representation $M$ of $G_k$ let $M_{\fin}$ be the union of its subspaces fixed by $G_l$ for finite extensions $l/k$ in $\kb$.

\begin{proposition}[Points in the weight-zero part]\label[proposition]{prop:geometry}
We have $H^0(U_{\kb},\cV)=V_2 B$. There is a canonical semisimple $G_k$-subrepresentation $W\subset V$ of weight zero, with $V/W$ of weights at least one at good places. There is a $G_k$-equivariant isomorphism
\begin{equation}\label{eq:fin}
 W_{\fin}\simeq
 (C(K\kb)/\iota B(\kb))\otimes_\Z\Q_2 .
\end{equation}
For each finite $l/k$ in $\kb$ this induces
\begin{equation}\label{eq:fixed}
 W^{G_l}\simeq (C(Kl)/\iota B(l))\otimes_\Z\Q_2 .
\end{equation}
The identifications commute with $K$-endomorphisms and extension of constants.
\end{proposition}

For $v\notin S$, put $q=q_v$, write $U_v$ for the special fiber of $\cU$ and set
\begin{equation}\label{eq:T}
 T_{v,j}=q^{-mj}\sum_{y\in U_v(\F_{q^j})}
 \tr(F_{q^j}\mid\cF_{\bar y})\qquad(j\ge1).
\end{equation}
Here a point lying over a closed point of degree $f$ uses the $(j/f)$-th power of its geometric Frobenius.

\begin{proposition}[Traces and the field of coefficients]\label[proposition]{prop:traces}
Uniformly in $v\notin S$ and $j\ge1$, after enlarging $S$,
\begin{equation}\label{eq:two}
 T_{v,j}=\tr(\sigma_v^j\mid V_B)-\tr(\sigma_v^j\mid aW)+R_{v,j},
 \qquad |R_{v,j}|\ll q_v^{-j/2}.
\end{equation}
On $M_a=(aW)(m)$ the arithmetic Frobenius polynomials $\det(T-\sigma_v\mid M_a)$ belong to $\OO_E[T]$, and their roots have modulus $q_v^m$ in every complex embedding.
\end{proposition}

\begin{proof}[Proof of \cref{thm:relative} from the propositions]
The Euler logarithm on $\Rea s>3/2$ gives
\[
 \log\Phi_a(C,m+s)=
  \sum_{v\notin S}\sum_{j\ge1}\frac{T_{v,j}}{j q_v^{js}}.
\]
A degree-$f$ closed point occurs $f$ times when $f\mid j$, so $f/j$ is the reciprocal of the power in its logarithm. Since $\sigma_v$ on $\Q_2(m)$ multiplies by $q_v^m$, \cref{prop:traces} yields
\begin{equation}\label{eq:relativeL}
 \Psi_a(s)=\frac{\exp h_a(s)}{L^S_{\ar}(M_a,m+s)},\qquad
 h_a(s)=\sum_{v\notin S}\sum_{j\ge1}\frac{R_{v,j}}{j q_v^{js}} .
\end{equation}
The series for $h_a$ converges absolutely and locally uniformly on $\Rea s>1/2$. The representation $M_a$ is continuous and unramified away from $S$ by the construction below. Its arithmetic weight in \cref{prop:analytic} is $2m$. After twisting by $-m$ it is the semisimple $aW$, whose invariants have dimension $r$ by \eqref{eq:fixed}. This dimension can be computed over $E$ before completing. Apply \eqref{eq:analytic} to the denominator to get \eqref{eq:relative} with $H_a=h_a-H_{M_a}$. The zero and pole assertions follow from \cref{prop:analytic}(i).
\end{proof}

%% file: geometry.tex
\section{The geometric source of the rank}\label{sec:geometry}

We prove \cref{prop:geometry}. The reason for using the \emph{dual} abelian scheme is that a point of $C$ gives a line bundle on $C^\vee$, and the Kummer sheaf of that same family recovers the covariant module of $C$. This lets us compare points and cohomology with exactly the same endomorphism action.

\subsection{The fixed part and the Leray projector}

Put $K'=K\kb$. By \cite[Theorems 6.8, 6.12 and 7.1]{Conrad} the trace commutes with extension to $\kb$, the trace map is injective, and $C(K')/\iota B(\kb)$ is finitely generated. The geometric fundamental group of $U$ is a quotient of $G_{K'}$. Consequently the sections of the Tate sheaf on $U_{\kb}$ are the compatible towers of $2$-power torsion in $C(K')$, tensored with $\Q_2$. Their images in the finitely generated quotient vanish. Indeed, a torsion subgroup of bounded exponent cannot contain a nonzero compatible tower. Conversely, every tower in $B(\kb)$ supplies such sections. This gives $H^0(U_{\kb},\cV)=V_2B$ equivariantly.

Let $f:Y=\cC^\vee\to U$ and let $T=[2]^*$. The relative Kummer sequence gives
\[
 R^1 f_*\Q_2(1)=V_2((\cC^\vee)^\vee)=\cV .
\]
At finite level the sheaf is the kernel of $[2^n]$ on the relative Picard functor, since units come from the base and admit \'etale-local roots. This kernel lies in the dual abelian scheme because geometric N\'eron--Severi groups of abelian varieties are torsion-free. Passing to the limit gives the displayed identification. The exterior algebra description of fiber cohomology \cite[Chapter I, Theorem 12.1]{AV} shows that $T$ acts on row $j$ of the Leray sequence by $2^j$. The distinct row scalars kill every differential from $E_2$ on. In total degree two the filtration has graded scalars $1,2,4$, so $(T-1)(T-2)(T-4)=0$. With
\[
 p_2(T)=\tfrac12(T-1)(4-T)
\]
we obtain a canonical isomorphism
\begin{equation}\label{eq:leray}
 V=H^1(U_{\kb},\cV)\simeq p_2(T)H^2(Y_{\kb},\Q_2(1)).
\end{equation}
For an actual endomorphism $u$ of $C$, the operation $(u^\vee)^*$ in this summand is $u$ on $\cV$, by relative Picard functoriality and biduality. All $K$-endomorphisms can be spread simultaneously by using finitely many additive generators of the endomorphism ring. We extend their action linearly on this summand.

\subsection{Removing the boundary}

Shrink $U$ at the outset so an ample bundle on $C^\vee$ extends to a relatively ample bundle on $Y$. Then $Y$ is quasi-projective. Resolve a projective closure, preserving the smooth open $Y$, and principalize the ideal of the reduced complement, with centers in the boundary \cite[Theorems 1.1, 1.3 and the paragraph on principalization on p.~3]{BMT}. This gives a smooth projective compactification $P/k$ with simple normal crossings boundary. Write
\[
 I=\im\bigl(H^2(P_{\kb},\Q_2(1))\longrightarrow H^2(Y_{\kb},\Q_2(1))\bigr),
 \qquad W=I\cap V .
\]
We explain both the kernel and the weights of this restriction. Over $\kb$, write $D_i$ for the geometric boundary components. Delete their pairwise intersections from $P_{\kb}$ to form $P^\circ$, and put $D_i^\circ=D_i\cap P^\circ$. This deletion leaves $H^2$ unchanged since cohomology with supports in codimension at least two vanishes in degrees below four. This follows by stratifying the support into smooth pieces and applying purity \cite[Theorem 16.7]{EC}. Localization for the disjoint divisors on $P^\circ$ gives the exact row
\begin{equation}\label{eq:boundary}
 \bigoplus_i\Q_2[D_i]\xrightarrow{c_1} H^2(P_{\kb},\Q_2(1))
 \longrightarrow H^2(Y_{\kb},\Q_2(1))
 \longrightarrow \bigoplus_i H^1(D_i^\circ,\Q_2).
\end{equation}
The row is $G_k$-equivariant with the natural permutation of summands. After an extension defining the strata and outside finitely many places, $H^1(D_i^\circ)$ has weights one and two only. In fact, localization on $D_i$ realizes it as an extension of a subspace of a sum of $\Q_2(-1)$ by a quotient of $H^1(D_i)$, by the same codimension-two deletion. Smooth proper base change and \cite[Th\'eor\`eme 1.6]{WeilI} give the weights. Taking a positive power of Frobenius to fix the components does not change this conclusion.

It follows that $I$ has weight zero and the quotient by $I$ has weights at least one. These statements concern the eigenvalues at all good places, after spreading out the finitely many varieties and strata. Any equivariant map from a weight-zero representation to the quotient is zero, since the Frobenius spectra are disjoint. Thus $I$ is intrinsic and stable under $T$ and all dual pullbacks, even though the maps need not extend to $P$. We have $W=p_2(T)I$ and $V/W$ of weights at least one. By \cref{lem:divisor}, $I$ and $W$ are semisimple. In particular for every finite $l/k$, each invariant of $I$ lifts to an invariant in the cohomology of $P$ and hence to a linear combination of divisor classes.

\subsection{Line bundles giving trace points}

For any abelian group $N$ write $N_\Q=N\otimes_\Z\Q$. Set
\[
 R=\Pic(Y_{\kb})_\Q,\qquad
 R_0=\im\bigl(\Pic^0_{P_{\kb}/\kb}(\kb)_\Q\longrightarrow R\bigr).
\]
Restriction gives an exact sequence
\begin{equation}\label{eq:picopen}
 0\longrightarrow\Pic(U_{\kb})_\Q
 \xrightarrow{f^*}R\longrightarrow\Pic(C^\vee_{K'})_\Q\longrightarrow0 .
\end{equation}
The zero section splits pullback. Divisors on the generic fiber extend by closure since $Y_{\kb}$ is regular. A vertical prime divisor maps onto a prime divisor on the base by properness and flatness. The fiber at its generic point is geometrically integral and smooth, so its pullback has one component of multiplicity one. These vertical classes generate the kernel by subtracting a principal divisor that agrees with the given divisor on the generic fiber.

The scalars of $T$ on the base, on the algebraically trivial part of the generic Picard group and on its N\'eron--Severi quotient are $1,2,4$, respectively. The last two follow from the theorem of the square, or from duality and the embedding of the geometric N\'eron--Severi group into homomorphisms to the dual. Thus the same square-free polynomial annihilates $T$ on $R$. By the zero section and the Poincar\'e bundle every point of $C(K')$ represents a line bundle on $C^\vee_{K'}$. We get
\begin{equation}\label{eq:pR}
 p_2(T)R\simeq C(K')_\Q .
\end{equation}

By divisor localization,
\[
 R/R_0\simeq\NS(P_{\kb})_\Q\big/\sum_i\Q[D_i].
\]
The geometric Chern map on $\NS(P_{\kb})$ is injective after tensoring with $\Q_2$ by Kummer and finite generation. Its restriction kernel on $P$ is given by \eqref{eq:boundary}. Therefore $c_1$ induces an injection $(R/R_0)\otimes_\Q\Q_2\hookrightarrow I$. Its image is exactly $I_{\fin}$. One inclusion follows from fields of definition of divisors, the other from the invariant lifting just proved. In particular $R_0$ is the kernel of the rational Chern map and is stable under $T$. Applying $p_2$ now gives
\begin{equation}\label{eq:c1}
 W_{\fin}\simeq \bigl(p_2(T)R/p_2(T)R_0\bigr)\otimes_\Q\Q_2.
\end{equation}

We identify $p_2(T)R_0$ inside \eqref{eq:pR}. Restricting line bundles gives a homomorphism
\[
 \bigl(\Pic^0_{P_{\kb}/\kb}\bigr)_{K'}\longrightarrow
 \Pic^0_{C^\vee_{K'}/K'}=C_{K'} .
\]
Its source is constant, so it factors through $\iota$ by the universal property of the trace over $\kb$. The projector acts as the identity on these generic algebraically trivial classes. Conversely, after shrinking $U$ at the outset, $\iota^\vee$ extends to a morphism $Y\to B^\vee$. Pull back the algebraically trivial line bundle representing any $b\in B(\kb)$ along this morphism. Its Chern class vanishes, so the pullback lies in $R_0$. Its generic restriction represents $\iota(b)$ and is unchanged by $p_2(T)$. This proves $p_2(T)R_0=\iota B(\kb)_\Q$. Equations \eqref{eq:pR} and \eqref{eq:c1} prove \eqref{eq:fin}.

All maps on the projected part are natural for dual pullback. On points this acts by the original endomorphism of $C$, as on \eqref{eq:leray}. Finally, each point over $K'$ or $\kb$ is defined over a finite extension of constants. For an invariant class over $l$, average a rational representative over a finite Galois extension of $l$ defining it and its conjugates. The sum of conjugate points is defined over $Kl$, and averaging in the kernel gives exactly $\iota B(l)_\Q$. Equivalently, fixed vectors on these locally finite rational modules are exact by averaging. Scalar extension commutes with these fixed spaces, by taking finite-dimensional orbit spans. This proves \eqref{eq:fixed} with its stated compatibilities and completes the proof of \cref{prop:geometry}.

%% file: frobenius.tex
\section{Separating one Frobenius polynomial}\label{sec:frob}

We prove \cref{prop:traces}. A pure subquotient at one coefficient place need not come with a specified number field of Frobenius polynomials. The feature we use here is that all roots of one particular absolute value occur in a single degree and with the same sign.

\subsection{The two largest weights}

After enlarging $S$, the compactly supported cohomology groups
\[
 M^i=H_c^i(U_{\kb},\cF)
\]
are unramified outside $S$ and compute the corresponding special-fiber groups with their Frobenius actions. For precision, use the compact-support base-change argument in \cite[proof of Theorem 9.18, p.~82]{BSD}. Choose a stable lattice and shrink the arithmetic curve once so that the constructible direct images with compact support of its reduction modulo the uniformizer are locally constant in all degrees. There are only finitely many degrees. The successive coefficient sequences give lissity at every finite level by kernels, cokernels and extensions, and the torsion base-change theorem applies at each level. Finiteness of the stalk cohomology gives the Mittag--Leffler condition. Passing to inverse limits and inverting the uniformizer proves the assertion. The boundary and proper cohomology used in \cref{sec:geometry} may be spread at the same time.

By Poincar\'e duality \cite[Theorem 24.1]{EC} and \cref{prop:geometry},
\begin{align}
 M^{2m}&=(aH^0(U_{\kb},\cV))^\vee(-m)= V_B^\vee(-m),\notag\\
 M^{2m-1}&=(aV)^\vee(-m)
      \twoheadrightarrow (aW)^\vee(-m).\label{eq:duality}
\end{align}
The first group has weight $2m+1$. In the second row the quotient has weight $2m$ and the kernel has weights at most $2m-1$. Since $\cF$ is pure of weight one by \cref{lem:local}, $M^i$ has weights at most $i+1$ for $i\le 2m-2$ by \cite[Th\'eor\`eme 3.3.1 and Corollaire 3.3.4]{WeilII}. The trace formula \cite[(1.4.5.1)]{WeilII} gives
\[
 T_{v,j}=q_v^{-mj}\sum_i(-1)^i\tr(F_v^j\mid M^i).
\]
Duality turns the two indicated traces into arithmetic Frobenius traces after this normalization. The sign in degree $2m-1$ is negative. All remaining terms have modulus bounded in total by $q_v^{-j/2}\sum_i\dim M^i$. This proves \eqref{eq:two}, for all powers with the same constant.

\subsection{Descent and integrality}

For a good $v$ of norm $q$, let $f_y=[\kappa(y):\kappa(v)]$ for $y\in|U_v|$. Work first in the formal variable $T$. The trace formula gives
\begin{equation}\label{eq:fiber}
 R_v(T)=\prod_{y\in|U_v|}\euler{T^{f_y}}{F_y}{\cF_{\bar y}}
   =\prod_i\det(1-TF_v\mid M^i)^{(-1)^{i+1}}.
\end{equation}
The left side and its inverse belong to $\OO_E[[T]]$ by \cref{lem:local}. Each coefficient involves finitely many closed points. The right side belongs to $E_\lambda(T)$, so $R_v$ belongs to $E(T)$. Indeed, bounding numerator and denominator degrees by those in one presentation over $E_\lambda$, the equations for a denominator with constant term one are linear over $E$. Only finitely many independent equations occur. Solvability over $E_\lambda$ implies solvability over $E$.

Write $R_v=P_v/Q_v$ in lowest terms with constant terms one. In \eqref{eq:fiber}, precisely the roots from the quotient in \eqref{eq:duality} have reciprocal-root modulus $q^m$. They occur in the numerator with no cancellation. They are the eigenvalues of $\sigma_v$ on $(aW)(m)$ because taking the dual and inverting Frobenius cancel. Moreover each such eigenvalue has the form
\[
 \beta=\frac{q^{m+1}}{\alpha},
 \qquad \alpha\ \text{a geometric Frobenius eigenvalue on } H^2(P_{\kb},\Q_2).
\]
This follows from the description of $W$ as a subquotient of $H^2(P_{\kb},\Q_2(1))$. Every conjugate of $\alpha$ has absolute value $q$, so every conjugate of $\beta$ has absolute value $q^m$. Thus selecting these reciprocal roots of $P_v$ with multiplicities is stable under $\Gal(\overline\Q/E)$. This proves descent of the selected factor even if the other cohomological factors have not been descended separately.

For integrality, fix a finite place of $E$. Both series $R_v$ and $1/R_v$ converge in its open unit disk over the completed algebraic closure. A zero of $Q_v$ there would be a zero of $P_v$ by $Q_vR_v=P_v$, contradicting coprimality. The same applies to $P_v$ by inversion. Every reciprocal root is therefore integral at every finite place. Equivalently for the selected roots one can use $\beta=q^{m-1}\overline\alpha$ with $m\ge1$. This proves the arithmetic assertion of \cref{prop:traces} and finishes the proof of \cref{thm:relative}.

%% file: products.tex
\section{Partial products at the rank point}\label{sec:products}

An analytic order need not determine the behavior of a sharply truncated Euler product. For the quotient \eqref{eq:psi}, the trace estimate \eqref{eq:prime} supplies the extra information. The numerator and the denominator have different tails when a cutoff on prime powers is replaced by a cutoff on closed points.

Keep the models of \cref{sec:rank} and $m\ge1$. Define
\begin{align*}
 P_C(X)&=\prod_{\substack{y\in|\cU|\\ q_y\le X}}
    \euler{q_y^{-(m+1)}}{F_y}{\cF_{\bar y}},\qquad
 P_B(X)=\prod_{\substack{v\notin S\\ q_v\le X}}
    \euler{q_v^{-1}}{\sigma_v}{V_B},\\
 \Psi_a^*(1)&=\lim_{s\to1}\frac{\Psi_a(s)}{(s-1)^r},\qquad
 \nu=\dim\bigl((\Sym^2 V_B)(-1)\bigr)^{G_k}
       -\dim\bigl((\textstyle\bigwedge^2 V_B)(-1)\bigr)^{G_k}.
\end{align*}
The dimensions are over $E_\lambda$. By \cref{thm:relative} the number $\Psi_a^*(1)$ is nonzero. Write $\gamma$ for Euler's constant.

\begin{theorem}[Relative partial product]\label{thm:product}
For some $\eta>0$ depending on the fixed representation and models,
\begin{equation}\label{eq:product}
 (\log X)^r\frac{P_C(X)}{P_B(X)}
  =2^{-\nu/2}e^{-\gamma r}\Psi_a^*(1)\bigl(1+O(X^{-\eta})\bigr).
\end{equation}
The formula applies to each irreducible twist by \cref{lem:column}. If $V_B=0$, the denominator and the correction $2^{-\nu/2}$ are both one.
\end{theorem}

\begin{proof}
Use the logarithm of each local determinant given by its power series. The eigenvalues after evaluation have modulus less than one, so this fixes all logarithms also for nonreal coefficients.

\paragraph{Matched prime powers.}
Put $D_{v,j}=T_{v,j}-\tr(\sigma_v^j\mid V_B)$ and
\[
 S(X)=\sum_{\substack{v\notin S,\ j\ge1\\ q_v^j\le X}}
                 \frac{D_{v,j}}{j q_v^j}.
\]
This is exactly the difference of the logarithms truncated to $q_y^h\le X$ in the numerator and $q_v^j\le X$ in the denominator. Indeed $j=f_y h$ and a closed point of degree $f_y$ supplies $f_y$ terms in \eqref{eq:T}. By \eqref{eq:two}, $D_{v,j}=O(1)$ and the trace term for $j=1$ is $-q_v^{-m}\tr(\sigma_v\mid M_a)$. Equations \eqref{eq:prime} and \eqref{eq:fixed} give
\begin{equation}\label{eq:D}
 A(X):=\sum_{\substack{v\notin S\\q_v\le X}}D_{v,1}\log q_v
  =-rX+O(X^{1-\delta_1})
\end{equation}
for some $\delta_1>0$. Here the errors $O(q_v^{-1/2}\log q_v)$ sum to $O_k(\sqrt X\log X)$ by bounding the number of places of each norm by $[k:\Q]$.

Integrate $1/(t\log t)$ against $dA(t)$ starting at $3/2$. The main term gives $-r\log\log X$ plus a constant. The endpoint error and the tail integral of the error against the derivative of this kernel are $O(X^{-\delta_1})$. For $j\ge2$ the omitted tail is
\[
 \ll X^{-\eta}\sum_{v\notin S}\sum_{j\ge2}q_v^{-j(1-\eta)}/j
 \ll_\eta X^{-\eta}\qquad(0<\eta<1/2).
\]
Thus for some $c\in\C$ and sufficiently small $\eta>0$,
\begin{equation}\label{eq:matched}
 S(X)=-r\log\log X+c+O(X^{-\eta}).
\end{equation}

\paragraph{The constant.}
The series in $D_{v,j}$ defines a logarithm of $\Psi_a$ on $\Rea s>1$ by absolute convergence after grouping and agreement on $\Rea s>3/2$. For real $u>0$, Stieltjes integration by parts gives
\[
 \log\Psi_a(1+u)=u\int_0^\infty S(e^t)e^{-ut}\,dt
                =r\log u+c+\gamma r+o(1)\qquad(u\downarrow0).
\]
The second equality uses $\int_0^\infty e^{-v}\log v\,dv=-\gamma$. The tail error in \eqref{eq:matched} decays exponentially in $t$, and the logarithmic singularity of the comparison term at zero is integrable. Exponentiation yields $e^c=e^{-\gamma r}\Psi_a^*(1)$ without any choice of a principal logarithm.

\paragraph{From prime powers to closed points.}
For $P_C$ we must restore powers $h\ge2$ with $q_y\le X<q_y^h$. Their total absolute contribution is at most
\[
 \dim\cF\sum_{\substack{h\ge2,\ y\in|\cU|\\ q_y^h>X}}
 \frac{q_y^{-h(m+1/2)}}h
 \ll X^{-\eta}\sum_{y\in|\cU|}q_y^{-2(m+1/2-\eta)} .
\]
The last sum is finite for $0<\eta<m/2$, since $\dim\cU=m+1$. This is the step that requires $m>0$. In $P_B$ the same argument for $j\ge3$ gives $O(X^{-\eta})$ for $\eta<1/6$. The remaining contribution to the denominator logarithm is
\begin{equation}\label{eq:squares}
 \frac12\sum_{\substack{v\notin S\\ \sqrt X<q_v\le X}}
              \frac{\tr(\sigma_v^2\mid V_B)}{q_v^2}.
\end{equation}
For every linear operator the trace of its square is the trace on the symmetric square minus the trace on the exterior square of the original action. Both square representations have integral Frobenius polynomials over $E$ by \cref{lem:local} and symmetric polynomials in the eigenvalues. They are pure of arithmetic weight two. They are semisimple by Faltings's semisimplicity theorem \cite[Appendix, Theorem 3]{AV}, since the algebraic group of a semisimple representation is reductive in characteristic zero, and $V_B$ is a direct summand. Apply \eqref{eq:prime} with $b=1$ and subtract. Partial summation against $1/(t\log t)$ on $(\sqrt X,X]$ gives, on decreasing $\eta$,
\[
 \eqref{eq:squares}
  =\frac{\nu}{2}\int_{\sqrt X}^{X}\frac{dt}{t\log t}
       +O(X^{-\eta})
  =\frac{\nu}{2}\log 2+O(X^{-\eta}) .
\]
We subtract this from \eqref{eq:matched} because the restored powers occur in $P_B$. Exponentiating gives \eqref{eq:product}. More precisely, if the exponents in \eqref{eq:prime} for $M_a$, $\Sym^2 V_B$ and $\bigwedge^2 V_B$ are $\delta_M,\delta_+,\delta_-$, any
\[
 0<\eta<\min\{1/6,m/2,\delta_M,\delta_+/2,\delta_-/2\}
\]
suffices, omitting zero representations. The factors of $1/2$ on the last two exponents come from the lower limit $\sqrt X$.
\end{proof}

\begin{example}[A constant elliptic curve]\label[example]{ex:constant}
Let $C$ be the pullback of an elliptic curve $B/\Q$ to $\Q(u)$ and $a=1$. On $\mathbb A^1_{\Z[1/S]}$ the identity $T_{p,j}=\tr(\sigma_p^j\mid V_2 B)$ gives $\Psi_a=1$ and $r=0$. The alternating square is $\Q_2(1)$. The Weil pairing identifies $(V_2 B)^{\otimes2}(-1)$ with $\End(V_2 B)$. Its invariants are $\End^0_\Q(B)\otimes\Q_2$ by Faltings's theorem \cite[Appendix, Theorem 4]{AV}. The action on the rational tangent line embeds $\End^0_\Q(B)$ into $\Q$ in characteristic zero. Hence the alternating line accounts for all the invariants and the twisted symmetric square has none. Thus $\nu=-1$ and $P_C(X)/P_B(X)\to\sqrt2$. More generally, for $a=1$, the tensor flip corresponds to minus the Rosati involution $\dagger$ under this identification, so $\nu=-\tr(\dagger\mid\End_k^0B)$, as in \cite[Theorem 10.2 and its proof]{BSD}.

Adding the section at infinity multiplies $\Psi_a(s)$ by $L^S(B/\Q,1,s+1)$ and the limit by its value at $s+1=2$. The tail from that section is $O(X^{-\eta})$ for every $\eta<1/2$ by absolute convergence. The order survives a change of model, but the constant can change.
\end{example}

When $V_B\ne0$, \eqref{eq:product} controls a ratio. An asymptotic for the original number-field product in the denominator would be additional information. For the classical partial-product problem and its second moment see \cite[\S\S3--5]{KKK}.

\begin{example}[A quadratic twist of rank one]\label[example]{ex:quadratic}
Let $J/\Q$ be an elliptic curve. The quotient map $J\to J/\{\pm1\}\simeq\mathbb P^1$ gives a quadratic extension $L=\Q(J)$ of $K=\Q(u)$. Take $A=J_K$ and the nontrivial character $\tau$. Remove the branch divisor from the line, and omit a finite set $S$ containing $2$ and all primes of bad reduction, so the double cover is \'etale over this open on every remaining fiber.

Every $L$-point of $J$ is a rational map $J\dashrightarrow J$ over $\Q$, hence a morphism by properness and regularity of the source curve. Subtracting the value at the origin gives an endomorphism by rigidity \cite[Chapter I, Corollary 1.2]{AV}. Precomposition by inversion fixes the constant maps and negates the endomorphisms. Thus
\[
 A(L)\otimes\Q=(J(\Q)\otimes\Q)\oplus\End^0_\Q J
\]
has a one-dimensional sign part, generated by the identity map. On the other hand $V_2 A$ is geometrically constant and the double cover is geometrically connected. Thus the sign twist has no geometric sections. By \cref{lem:column} and \cref{prop:geometry}, $V_B=0$ for this summand of the Weil restriction.

The local calculation is exact. Put $b_{p,j}=p^j+1-\#J(\F_{p^j})$. At an unramified point of $\mathbb P^1(\F_{p^j})$, the number of $\F_{p^j}$-points of the fiber is one plus the sign of Frobenius on its two sheets. At a rational branch point this count is one. Subtracting the point count of the line gives the sum of the signs on the open as $-b_{p,j}$. The trace of the constant degree-one sheaf is $b_{p,j}$, so
\[
 T_{p,j}=-p^{-j}b_{p,j}^{\,2},\qquad
 \Phi_{1,\tau}(A/K,1+s)=L^S_{\ar}(V_2J\otimes V_2J,1+s)^{-1}.
\]
The equality follows by summing the Euler logarithms. The normalized tensor has one invariant by the Weil pairing and Faltings's theorem \cite[Appendix, Theorem 4]{AV}. This recovers the simple zero at $t=2$. In \eqref{eq:product} we have $P_B=1$, $\nu=0$ and $r=1$, so $\log X$ times the partial product tends to $e^{-\gamma}\Psi_a^*(1)$.
\end{example}

%% file: zeta.tex
\section{Equivariant orders on arithmetic schemes}\label{sec:zeta}

We prove \cref{thm:zeta}. First we determine the effect of removing an orbit of boundary divisors. In characteristic zero this allows us to compute on a smooth projective model over a ring of integers. Its three highest cohomological degrees detect units, the connected Picard variety and the N\'eron--Severi group. In positive characteristic we use scalar zeta orders on quotients and descent of rational functions to separate conjugate characters.

\subsection{Independence of the finite map and localization}\label{sec:localization}

The dimensions of $P_x$ are uniformly bounded by finiteness of $\pi$ and quasi-compactness. The two commuting actions factor through finite groups. All local roots have modulus one, giving absolute convergence for $\Rea s>d$. For each rational prime $p$ choose $\ell\ne p$ and a realization of $\rho$ over $E_\lambda$. The product of the factors over $p$ equals
\begin{equation}\label{eq:intrinsic}
 \prod_i\det\bigl(1-p^{-s}F_p\mid
      \Hom_G(\rho,H^i_c(Y_{\overline{\F}_p},E_\lambda))\bigr)^{(-1)^{i+1}} .
\end{equation}
Indeed the higher direct images for a finite map vanish by proper base change, and the stalk of $\pi_*E_\lambda$ is the space of functions on the geometric fiber. Taking $\Hom_G(\rho,-)$ is exact by averaging. Apply the trace formula to this summand. Independence of the auxiliary prime follows from the original permutation description. In particular one may take an odd prime at $p=2$.

Write $Z_\rho(Y,s)$ for this intrinsic product. Formula \eqref{eq:intrinsic} is multiplicative for $G$-stable decompositions into an open and its closed complement by the compact-support exact sequence. We may compute on different models with different finite target maps. In the original setting one can replace $X$ by
\[
 Y/G=\operatorname{Spec}_X\bigl((\pi_*\OO_Y)^G\bigr).
\]
On affine opens the map is finite by the monic orbit polynomials. Its geometric fibers are single orbits. In fact, for finitely many algebra generators $b_i$ the polynomial $\prod_{g\in G}(T-\sum_i t_i\,g b_i)$ has invariant coefficients. Two geometric points over the same quotient point give the same polynomial in independent variables $t_i,T$. Unique factorization identifies their tuples of values up to a single group element. It follows that a stable open is saturated and descends to an open of the quotient. For a quasi-projective scheme over an affine base with base-preserving action, a quotient is obtained by gluing these affine quotients. Every finite orbit lies in an affine open, and intersecting its translates gives an invariant affine open by separatedness.

\begin{lemma}[Boundary multiplicities]\label[lemma]{lem:loc}
Let $Y'$ be a nonempty stable open of $Y$, and let $\Delta$ be the set of prime divisors contained in $Y\setminus Y'$. Passing from $Y$ to $Y'$ increases both sides of \eqref{eq:zeta} by $m_\rho(\Q[\Delta])$. The required continuation and finiteness of the ranks transfer in either direction.
\end{lemma}
\begin{proof}
Normality gives the equivariant exact sequence
\begin{equation}\label{eq:loc}
 0\to\units{Y}\to\units{Y'}\to\Z[\Delta]\to\Cl Y\to\Cl Y'\to0 .
\end{equation}
For the analytic change work on the quotient just constructed. For each irreducible component $D$ of dimension $d-1$ in the image of the complement, restrict to a normal dense open of $D$ on which the geometric-fiber permutation sheaf is locally constant. Such an open exists by constructibility for a finite map. Remove intersections with other components and choose an auxiliary prime invertible on this open, separately for each $D$. On the generic fiber the Galois orbits of geometric points correspond to the field factors of the reduced finite algebra. Each field factor contributes one orbit even if it has an inseparable part. Thus the Galois-invariant functions are the permutation module on the prime divisors above $D$. This description respects $G$. Its $\rho$-multiplicity is the pole order at $d-1$ of the component product by the weight-zero case of \cite[Theorem 9.18]{BSD}. The representation has finite image, so semisimplification does not change it. This also gives meromorphic continuation across the point. All leftover strata have dimension at most $d-2$ and absolutely convergent logarithm for $\Rea s>d-2$. The removed product has order $-m_\rho(\Q[\Delta])$, giving the asserted increase. When $d=0$ the open is all of $Y$.
\end{proof}

Two separated integral models of the same function field with the same $G$-action have isomorphic stable dense opens. Indeed, restrict the birational identification to an isomorphism and take common domains of the finitely many translates, using separatedness for agreement. Thus it suffices to compute on one convenient model. For the scalar formula \eqref{eq:tate4} the same proof works on a possibly nonseparated normal integral scheme by passing first to an affine dense open. The divisor sequence is unchanged and each complementary component can be evaluated on its own affine dense open, with the lower-dimensional remainder treated by convergence.

\subsection{A smooth model in characteristic zero}

Suppose the function field of $Y$ has characteristic zero. Write $n=d-1$ and let $F$ be its constant number field. Choose generators of the function field over $\Q$ and include all their translates. Projective closure in permutation coordinates, followed by functorial resolution \cite[Theorem 1.1]{BMT}, gives an integral smooth projective $\Q$-scheme $P$ with the prescribed action. Over $F$ it is geometrically integral. The action can permute the embeddings of $F$. After removing a finite set $S$ of rational primes, including $2$ and all primes ramified in $F$, there is a smooth projective model $\cP/\Z[1/S]$ with the action and group law extended. We can arrange that $\cP$ is smooth projective with geometrically integral fibers over $\OO_{F,S}$, where all primes over $S$ are inverted. Indeed the morphism to $\Spec F$ comes from the constants by normality, and the asserted properties of its spread hold after shrinking the arithmetic base. Tensoring the translates of an ample bundle supplies an invariant polarization for hard Lefschetz. We can use $\cP/G$ as target. In making this choice of $S$ we also omit all bad primes of the Albanese variety $J/\Q$ defined below.

Write $H_\rho^i=\Hom_G(\rho,H^i(P_{\overline\Q},E_\lambda))$, with $\lambda\mid2$. If $n\ge1$, \eqref{eq:intrinsic}, smooth proper base change and hard Lefschetz \cite[Th\'eor\`eme 4.1.1]{WeilII} give
\begin{equation}\label{eq:projective}
 Z_\rho(\cP,n+z)=
 L^S(H_\rho^0,z)\,
 \frac{L^S(H_\rho^2,2+z)}{L^S(H_\rho^1,1+z)}\,R_\rho(z).
\end{equation}
Indeed, in relative codegree $i$ we have $H^{2n-i}\simeq H^i(-(n-i))$, using the inverse isomorphism for $i>n$. Its Euler product occurs with exponent $(-1)^i$. For $i\ge3$ the logarithm at $p$ is $O(p^{-i/2-\Rea z})$ locally uniformly on $\Rea z>-1/2$, so $R_\rho$ is holomorphic and nonvanishing there. For $n=1$ the degree-two factor on the right comes from degree zero on the left. For $n=0$ keep only $L^S(H_\rho^0,z)$. All cohomology groups include all geometric components.

\paragraph{Units.}
For a finite-image representation $M$ of $G_\Q$, let $c$ denote complex conjugation and $D_p$ a decomposition group. The incomplete Artin function in the geometric convention satisfies
\begin{equation}\label{eq:artin}
 \ord_0 L^S(M,z)=
 \dim M^{c=1}-\dim M^{G_\Q}+\sum_{p\in S}\dim M^{D_p}.
\end{equation}
For the product over all finite places this follows from the Artin functional equation and the order at one, as recorded in \cite[pp.~5--6, 8, 18]{PY}. More explicitly, the completed order at zero is minus the trivial multiplicity, and the gamma factors have pole order $\dim M^{c=1}$. Geometric Frobenius replaces the usual representation by its dual, preserving these dimensions. Omitting a prime adds the multiplicity of $1$ on inertia invariants, which is $\dim M^{D_p}$. Meromorphy here is the classical meromorphy of Artin functions.

The degree-zero group is the permutation module on the embeddings of $F$ in $\overline\Q$. Its $c$-orbits are the infinite places and its $D_p$-orbits are the places over $p$. The global invariants form a trivial line. Taking $M=H_\rho^0$ in \eqref{eq:artin} therefore gives the $\rho$-multiplicity of the permutation module on all these places minus one trivial representation. The logarithmic embedding of the $S$-units identifies precisely this representation over $\C$ with $\OO_{F,S}^\times\otimes\C$. In fact the kernel is torsion and the image spans the product-formula hyperplane using normalized absolute values. The action on places agrees with inverse pullback on functions. Since $(\cP\to\Spec\OO_{F,S})_*\OO_{\cP}=\OO_{F,S}$, this contribution is $m_\rho(\units{\cP})$.

\paragraph{Divisor classes modulo algebraic equivalence.}
The arithmetic representation $(H_\rho^2)^\vee$ satisfies \cref{prop:analytic}(i) with $b=1$ by \cref{lem:local}. The representation $H^2(P_{\overline\Q})(1)$ is semisimple by \cref{lem:divisor}. For a semisimple module the invariant dimension agrees with that of its dual. Thus
\[
 \ord_{z=0}L^S(H_\rho^2,2+z)=-m_\rho(\NS(P/\Q)),
 \quad
 \NS(P/\Q)=\im\bigl(\Pic(P)\to\NS(P_{\overline\Q})\bigr).
\]
Here the descent of divisor classes uses all components, as in \cref{lem:divisor}.

\paragraph{The connected Picard variety.}
Let $J$ be the product of the Albanese varieties of the geometric components descended to $\Q$, equivalently the Weil restriction from $F$ of the Albanese of $P$ viewed over $F$. The covariant action of $G$ on Albanese varieties gives a left action on $J$. The dual $J^\vee$ is $\Pic^0_{P/\Q}$ with action $(g^{-1})^\vee$. Consequently $H^1(P_{\overline\Q})\simeq H^1(J_{\overline\Q})$ with inverse pullback on both sides. This follows from Kummer and duality and requires no rational base point.

To track the character, decompose $V_2J=\bigoplus_\sigma \sigma\otimes M_\sigma$ over $E_\lambda$. Then $H_\rho^1\simeq M_{\rho^\vee}^\vee$. A rank-one idempotent $p$ in the $\rho^\vee$-block acting on $J$ satisfies $H^1(J)p\simeq H_\rho^1$ as Galois modules. By \cref{prop:analytic}(iii),
\[
 \ord_{z=0}L^S(H_\rho^1,1+z)
 =m_{\rho^\vee}(J(\Q))=m_\rho(\Pic^0_{P/\Q}(\Q)).
\]
For the last equality the point representation is rational, hence dual characters have equal multiplicity, and the sum of the translates of a polarization gives an equivariant isogeny $J\to J^\vee$.

\paragraph{Assembly.}
Restriction $\Pic(\cP)\to\Pic(P)$ is onto by divisor closure on the regular model. Its vertical kernel comes from $\Pic(\OO_{F,S})$, a finite group, by geometric integrality and smoothness over the constant ring. After tensoring with $\Q$, the kernel of $\Pic(P)\to\NS(P/\Q)$ identifies with $\Pic^0_{P/\Q}(\Q)_\Q$. For surjectivity to this connected part one may represent a rational Picard point after finite Galois extension and tensor its conjugate bundles to descend a positive multiple. Any kernel in passage to geometric classes is torsion by the same norm argument. Hence the two Picard contributions together give $-m_\rho(\Pic\cP)$ in \eqref{eq:projective}. These groups have finite rank by Mordell--Weil and N\'eron--Severi. When $n=0$ the model has finite class group and the unit calculation suffices. The analytic inputs give meromorphy on $\Rea z>0$ and a neighborhood of zero. Equation \eqref{eq:loc} and \cref{lem:loc} now prove \cref{thm:zeta} in characteristic zero.

\subsection{Finite fields and individual characters}\label{sec:poszeta}

Now $Y$ has characteristic $p>0$. First, the scalar formula holds for any normal integral scheme of finite type over $\F_p$. Take its regular locus, smooth over the perfect field $\F_p$. The divisor theorem for smooth projective varieties over finite fields \cite[Main Theorem]{TateP} supplies the hypothesis of \cite[Corollary 2.8]{EKQ}, which gives \eqref{eq:tate4} there. One can apply that result over the full constant field on a smooth geometrically integral dense open, using \cref{lem:loc} to return to the original model. In particular no smooth projective compactification is required. Finite generation up to rank can also be seen directly. Units modulo constants inject into the group of divisors on the boundary of a normal proper model of an affine dense open. For the class group on a smooth dense open, one can use a finite flat cover admitting a smooth projective compactification, as in the proof of \cite[Corollary 2.8]{EKQ}. Restriction from that compactification is onto its Picard group on the open, and its Picard group has finite rank by N\'eron--Severi and finiteness of points over a finite field. Pullback to the cover is injective rationally by the norm. The sequence \eqref{eq:loc} suffices to add back the complement. In dimension zero the scalar order at $-1$ and both ranks are zero.

By \cref{lem:loc} and the finite quotient, we can take $Y$ affine. For each subgroup $H\le G$, the multiplicity space for $\C[G/H]$ is the space of $H$-invariants. On passing through $Y\to Y/H$, the invariant direct image of the constant sheaf is constant, since each geometric fiber is one orbit. Formula \eqref{eq:intrinsic} gives
\[
 Z_{\C[G/H]}(Y,s)=\zeta(Y/H,s).
\]
We use additivity in the representation for orders and multiplicities. The quotient is normal by integral closedness of the invariant ring in its fraction field. Its units are the $H$-invariant units. Also
\begin{equation}\label{eq:classinv}
 \Cl(Y/H)_\Q\simeq(\Cl Y)_\Q^H .
\end{equation}
Indeed pass to the effective group $H'$ obtained by dividing out the kernel. Pullback and pushforward on Weil divisors descend to classes by the valuation and norm formulas. Their composites are multiplication by $|H'|$ downstairs and $\sum_{h\in H'}h$ upstairs. To check the latter on a prime, the primes above its image form one orbit, with common ramification index $e$ and residue degree $f$. The rank of the finite torsion-free algebra over the downstairs discrete valuation ring is the number of primes times $ef$, by reduction modulo a uniformizer. Thus the stabilizer has order $ef$, including the full inseparable residue degree. This proves \eqref{eq:classinv}. The scalar result now proves \eqref{eq:zeta} for every permutation representation $\C[G/H]$.

It remains to separate the complex irreducibles. The product is rational in $T=p^{-s}$ by \eqref{eq:intrinsic}. The power traces on each multiplicity space in the local definition are
\[
 \tr(F_x^j\mid\Hom_G(\rho,P_x))
 =\frac1{|G|}\sum_{g\in G}\chi_\rho(g^{-1})\tr(gF_x^j\mid P_x).
\]
The second trace is an integer. The Taylor series therefore has coefficients in the character field, and conjugating the character conjugates the series. The linear recurrence argument of \cref{sec:frob} descends the rational functions to the same fields. The order at $T=p^{1-d}$ is constant on each Galois orbit of characters, since this is a rational point and $dT/ds\ne0$ there. The right side has the same property by its rational structure.

For completeness, the sum of the distinct characters in an orbit is rational-valued and constant on the generators of any cyclic subgroup. Such class functions are spanned over $\Q$ by the characters of $\C[G/C]$ for cyclic subgroups $C$. Choose one subgroup in each conjugacy class of cyclic subgroups and evaluate the permutation characters on chosen generators. Ordering by subgroup size gives a triangular matrix, since a fixed coset requires containment up to conjugacy. Its diagonal entries are $|N_G(C):C|$. This proves the spanning assertion. The formula thus holds on each orbit sum, and division by the orbit size proves it for each $\rho$. This finishes \cref{thm:zeta}.

%% file: scalar.tex
\section{The scalar identities and positive-characteristic ranks}\label{sec:scalar}

We first give the comparison of orders suggested by Tate's Afterthought~2. This permits two different uses of \cref{thm:zeta}. In characteristic zero the rank formula already proved gives the divisor pole. In positive characteristic the known divisor theorem gives the rank, which we then project onto each endomorphism summand.

\subsection{The total space and the base}

Let $X_0/K$ be as in \cref{cor:scalar}. Choose an integral regular affine arithmetic model $\cU$ and a smooth projective spread $f:\cX\to\cU$ of $X_0$ with geometrically integral fibers. Both schemes are regular and integral. Write $n=\dim X_0$, and assume $n>0$, since in dimension zero both assertions are trivial. Applying the finite-field trace formula on every fiber and hard Lefschetz as in \eqref{eq:projective} gives
\begin{equation}\label{eq:ratio}
 \frac{\zeta(\cX,t+n)}{\zeta(\cU,t)}
  =\frac{\Phi_2(X_0/K,t+2)}{\Phi_1(X_0/K,t+1)}\,R(t).
\end{equation}
This holds first in absolute convergence on $\Rea t>D$. In relative codegree $i\ge3$ the local logarithm is $O(q_y^{-\Rea t-i/2})$, so $R$ has an absolutely convergent logarithm for $\Rea t>D-3/2$.

The identity $f_*\OO_{\cX}=\OO_{\cU}$ gives equality of units and, by the projection formula, injectivity of $f^*$ on Picard groups. We have
\begin{equation}\label{eq:picseq}
 0\longrightarrow\Pic(\cU)\xrightarrow{f^*}\Pic(\cX)
 \longrightarrow\Pic(X_0)\longrightarrow0 .
\end{equation}
As in \eqref{eq:picopen}, closure extends a divisor on the generic fiber. Properness gives closed images of vertical prime divisors and flat going-down forces these images to have codimension one. The smooth geometrically integral fibers ensure that pulling back such a prime divisor gives exactly one prime divisor with multiplicity one.

Numerical triviality for a divisor over $K$ may be tested after algebraic closure by pushing down curves from finite extensions and using the projection formula. Over the algebraic closure, numerical triviality is equivalent to algebraic triviality of a positive multiple \cite[Definition 6.1 and Theorem 6.3(a),(b)]{Kleiman}. The image of $\Pic(X_0)$ in the geometric N\'eron--Severi group thus has rank $\rho_K(X_0)$. Formation of the identity component of the Picard scheme commutes with field extension \cite[Proposition 5.3]{Kleiman}. The map from line bundles to $K$-points of the Picard scheme is injective and becomes surjective over a finite Galois extension admitting a point of $X_0$, by \cite[Theorem 2.5]{Kleiman}. Such an extension exists by smoothness, and the hypothesis on the universal direct image of the structure sheaf holds by geometric integrality and properness. Taking the norm of a representing bundle realizes the extension degree times the given Picard point over $K$. Thus
\begin{equation}\label{eq:picrank}
 \rk\Pic(X_0)=\rho_K(X_0)+\rk\Pic^0_{X_0/K}(K).
\end{equation}
Only the point group of the identity component occurs here. No smoothness of the Picard scheme is needed.

By \eqref{eq:tate4} and \eqref{eq:picseq} the order on the left of \eqref{eq:ratio} at $t=D-1$ is $-\rk\Pic(X_0)$. Hence, whenever one of the two $\Phi_i$ is continued to the indicated point from the right, \eqref{eq:ratio} continues the other there and gives
\begin{equation}\label{eq:sum}
 -\ord_{D+1}\Phi_2+\ord_D\Phi_1
   =\rho_K(X_0)+\rk\Pic^0_{X_0/K}(K).
\end{equation}

\begin{proof}[Proof of \cref{cor:scalar}]
In characteristic zero take $J=\Alb_{X_0/K}$, the dual of $\Pic^0_{X_0/K}$. Kummer gives $H^1(X_{0,\Kb})(1)=V_2 J^\vee=H^1(J_{\Kb})(1)$, since the geometric N\'eron--Severi group is finitely generated. This comparison uses no rational point of $X_0$. It identifies the factors on a common open. A polarization over $K$ gives equality of the ranks of $J$ and $J^\vee$. The characteristic-zero case of \cref{thm:rank} and \eqref{eq:deletion} now give the assertion for $\Phi_1$. Equation \eqref{eq:sum} gives the order for $\Phi_2$, whose stated continuation domain also follows from \cite[Theorem 9.18]{BSD} applied to $R^2 f_*\Q_2$ of weight two. This argument uses the dyadic comparison only over number fields.

In characteristic $p$, on any given model take a finite stratification into affine locally closed subschemes over the finite field. The trace formula on each stratum gives rationality of the products in $p^{-t}$ on the whole model, without a separatedness requirement. By \cite[Main Theorem]{TateP} the divisor cycle map is onto for every $\ell\ne p$. The equivalence (3)--(4) of \cite[Corollary C, p.~4]{EKQ} therefore gives the $\Phi_2$ assertion. Equation \eqref{eq:sum} gives the $\Phi_1$ assertion. For $K$ finite the rank in degree one is zero and the same fact follows immediately from purity.
\end{proof}

\subsection{The generalized eigenspace in positive characteristic}

\begin{proof}[Proof of \cref{thm:rank} in characteristic $p$]
By \cref{lem:column} use $C$ and $a$ over $K$. Let $k=\F_q$ be the full field of constants. If $D=0$, then the point group is finite and the local roots have modulus $q^{1/2}$, giving order zero at $t=0$ for every summand. Take $D>0$ and choose a smooth geometrically integral affine $U/k$ of dimension $D$ with abelian scheme $\cC/U$. Shrink so a finite set of generators of $C(K)$ extends to sections, possible by finite generation. Thus $\cC(U)=C(K)$.

Set $\cV=V_\ell\cC$ with $\ell\ne p$ and $V=H^1(U_{\kb},\cV)$. The Kummer and Hochschild--Serre maps give endomorphism-equivariant injections
\begin{equation}\label{eq:Kummer}
 C(K)\otimes\Q_\ell\hookrightarrow H^1(U,\cV)
   \hookrightarrow V^{G_k}.
\end{equation}
Indeed, at level $\ell^n$ Kummer injects $\cC(U)/\ell^n\cC(U)$ into $H^1(U,\cC[\ell^n])$. The groups of sections of the finite torsion sheaves are finite, so their $\lim^1$ vanishes. Taking the limit and inverting $\ell$ gives the first map. The kernel of the second is $H^1(k,H^0(U_{\kb},\cV))$. On the geometric sections Frobenius has weight $-1$, as can be tested on a stalk after raising Frobenius to the degree of a closed point. Thus $F_q-1$ is invertible there, and this kernel vanishes.

By the trace formula and duality, as in the statement of \cite[Proposition 1.11(ii)]{EKQ}, the order at $t=D$ of the full product for $C$ is the algebraic multiplicity of $1$ on $V$. Indeed the top compact-support term for $\cV^\vee$ is pure of weight $2D+1$ when nonzero, by duality with the geometric sections. Terms through degree $2D-2$ have weights at most $2D-1$. The term in degree $2D-1$ is $V^\vee(-D)$ and occurs in the numerator. Here duality uses ordinary $H^1$ on the other side, as in the statement of that proposition, correcting the compact-support subscript in its proof. Its eigenvalue $q^D$ corresponds to $1$ on $V$, with generalized multiplicity. The change of variable $q^{-t}$ has nonzero derivative at $D$.

By \cref{cor:scalar} applied to $C$, the order equals $\rk C(K)$, using a polarization. Thus the image of \eqref{eq:Kummer}, contained in the ordinary fixed space, already fills the generalized $1$-eigenspace. Applying $a$ after extending coefficients gives its exact dimension on $aV$. The same trace calculation for $(a\cV)^\vee$ gives this dimension as the order of $\Phi_a(C,t)$. With \eqref{eq:columnpoints} this proves \eqref{eq:rank}. Finally \cref{lem:local}, the trace formula and the descent argument for \eqref{eq:fiber} give rationality over $E$ in $q^{-t}$ on a model over $k$, or in $p^{-t}$ over $\F_p$. For an arbitrary model apply this argument to the projected sheaf on every member of a finite affine stratification as above, then multiply. The order comparison under shrinkage follows separately from \eqref{eq:deletion}.
\end{proof}

%% file: consequences.tex
\section{The sign representation and a cycle criterion}\label{sec:last}

\subsection{Recovering twisted orders from the zeta formula}

The equivariant zeta theorem contains a second proof of \eqref{eq:rank} for $e=1$. We give this argument separately to indicate the analytic information supplied by the zeta calculation alone.

\begin{proposition}\label[proposition]{prop:odd}
For every $K$ as in \cref{thm:rank}, the order formula \eqref{eq:zeta} and its meromorphic continuation imply \eqref{eq:rank} with $e=1$ for every complex $\tau$.
\end{proposition}
\begin{proof}
Take $\tau$ irreducible, $C=\Res_{L/K}A_L$ as in \cref{lem:column}, and $g=\dim C>0$. The zero-dimensional case is immediate. Use the coefficient action on $C$ and form
\[
 \Gamma=G\times\{1,-1\},\qquad \rho=\tau^\vee\boxtimes\sgn .
\]
The second factor acts by inversion on $C$. Choose a regular affine arithmetic base $\cU$ with a projective abelian scheme $f:\cC\to\cU$ and the action extended. The finite quotient by $\Gamma$ exists by \cref{sec:localization}. The dimension of $\cC$ is $D+g$.

The units and the vertical kernel in \eqref{eq:picseq} come from the base. Inversion is trivial there and on $\NS(C_{\Kb})_\Q$ by the Chern class injection into degree two, and is multiplication by $-1$ on $C^\vee=\Pic^0_{C/K}$. An invariant polarization identifies the point modules of $C$ and its dual up to isogeny with the inverse-dual action on the latter. Rationality of the point representation then gives
\[
 \ord_{D+g-1} Z_\rho(\cC,s)
       =-m_{\tau^\vee}(C(K))=-m_\tau(A(L)).
\]

For the other calculation, group \eqref{eq:intrinsic} over the closed points $y$ of $\cU$. This is the relative trace formula, obtained by applying compact-support cohomology on the base to the proper direct images of $\cC$ and taking the exact $\rho$-multiplicity functor. By \cite[Chapter I, Theorem 12.1]{AV} inversion acts by $(-1)^i$ on $R^i f_*E_\lambda$, so the sign projector kills the even relative degrees. This remains true in characteristic two, where we take $\ell\ne2$. An invariant ample class identifies the highest odd degree $2g-1$ with $H^1(-(g-1))$. The $\tau^\vee$-multiplicity space for inverse pullback on $H^1(C)$ is $H^1(C)p_\tau$, hence $H^1(A)\otimes\tau$ by \eqref{eq:columns}. We obtain
\begin{equation}\label{eq:odd}
 Z_\rho(\cC,D+g-1+z)
   =\Phi_{1,\tau}(A/K,D+z)^{-1}R_{\rm odd}(z).
\end{equation}
For every remaining odd codegree $i\ge3$, the local logarithm is $O(q_y^{-(D-1+i/2+\Rea z)})$. Thus $R_{\rm odd}$ is holomorphic and nonvanishing on $\Rea z>-1/2$. Continuation and comparison of the two orders give the result.
\end{proof}

For an elliptic curve with $G$ trivial, the quotient by inversion has generic fiber the projective line. There are no lower odd degrees, and the sign product is precisely the reciprocal of the degree-one product. This explains the two minus signs in the proof. In general the argument supplies the orders and meromorphic germs for $e=1$. It does not by itself give the zero-free half-plane in characteristic zero or the trace quotient \eqref{eq:relative}.

\subsection{A test for algebraicity on a fourfold}

The degree-two argument uses algebraicity of rational Hodge classes of type $(1,1)$. For comparison we record what the analytic pole counts in middle degree on a fourfold. Here we use dyadic comparison in degree four over the given finitely generated field, beyond \cref{lem:divisor}.

\begin{proposition}\label[proposition]{prop:hodge}
Let $X_0/K$ be smooth projective and geometrically integral of dimension four, with $K$ finitely generated over $\Q$. Fix $K\hookrightarrow\C$ and a finite extension $L/K$ in $\C$ over which the algebraic Galois group on $H^4(X_{0,\Kb},\Q_2(2))$ with its cyclotomic coordinate is connected. Put
\[
 h=-\ord_{D+2}\Phi_4(X_{0,L}/L,t).
\]
Then $h$ is the dimension of the space of rational Hodge classes in $H^4(X_0(\C),\Q(2))$, unchanged by further finite extension. The rational Hodge conjecture in degree four for this complex variety is equivalent to the existence of $h$ codimension-two cycles $Z_i$ with rational coefficients defined over $L$ such that
\[
 \det\bigl(\deg(Z_i\cdot Z_j)\bigr)_{1\le i,j\le h}\ne0 .
\]
\end{proposition}
\begin{proof}
Such an extension exists by killing the finite component group. For $H^4(2)$ the dyadic case of \cite[Theorem A]{GoelMT} identifies this connected group with the scalar extension of the Mumford--Tate group including the Tate coordinate. The representation is semisimple by polarizability. Apply \cite[Theorem 9.18]{BSD} to the untwisted pure weight-four sheaf on a smooth projective spread over a regular model with $2$ invertible. Its polynomials are integral by \cite[Th\'eor\`eme 1.6]{WeilI}. The theorem counts the invariants after twisting by two, proving the dimension claim. A finite-index subgroup has the same connected closure.

An invertible intersection matrix gives independent classes, so dimension gives sufficiency. Conversely assume algebraicity and choose representatives of a basis over $\C$. Each integral subvariety in those representatives can be replaced by a cycle over $\Kb$ in the same geometric connected component of the Hilbert scheme. Indeed the component is defined over the algebraically closed field $\Kb$ and has a $\Kb$-point, and the cycle class is constant in the connected flat family \cite[Remark 46]{CS}. After a finite Galois extension of $L$ the resulting cycles are defined. Their dyadic classes are $G_L$-invariant by comparison, so averaging their conjugates descends representatives to $L$ without changing the classes. Betti--\'etale comparison gives the same equality for rational Betti classes.

Finally the rational Lefschetz decomposition splits the Hodge classes into primitive degree four, the ample class times primitive divisor classes, and the line of its square. The summands are orthogonal for the intersection form. By the Hodge--Riemann bilinear relations the form on real classes of Hodge type $(2,2)$ is definite on each summand with alternating signs \cite[proof of Proposition 22]{CS}. Its restriction to the rational Hodge classes is therefore nondegenerate. This proves necessity.
\end{proof}

The pole determines how many independent cycles would suffice. The argument gives no construction of those cycles. Likewise the order results and \eqref{eq:product} leave open the arithmetic interpretation of the full leading coefficient over fields of positive transcendence degree in characteristic zero.

\section*{Use of AI and verification}
OpenAI's Codex was used in developing and checking arguments, locating and comparing source texts, preparing the English manuscript and reviewing it in separate AI sessions. The checks included a comparison of the cited statements with the hypotheses used here. We rely on the specified versions of the cited preprints as mathematical sources. Their proofs have not been independently reconstructed in full. The present manuscript has not undergone independent human peer review or formal verification.

%% file: references.bib
@misc{Tate,
  author = {John Tate},
  title = {Algebraic cohomology classes},
  howpublished = {AMS Summer Institute on Algebraic Geometry, Woods Hole},
  year = {1964},
  note = {\href{https://jmilne.org/math/Documents/woodshole.pdf\#page=166}{Lecture manuscript}, pp.~1--24, in the collected scan, pp.~166--189}
}

@misc{BSD,
  author = {{OpenAI}},
  title = {The {Birch} and {Swinnerton-Dyer} conjecture for abelian varieties over number fields},
  howpublished = {OpenAI Math Release, preprint, December 25},
  year = {2026},
  note = {\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/paper.pdf}{Family 387, paper VII, revision \texttt{0364b3e06d1c}}}
}

@misc{Twists,
  author = {{OpenAI}},
  title = {Artin twists and the equivariant {Birch} and {Swinnerton-Dyer} conjecture},
  howpublished = {OpenAI Math Release, preprint, December 25},
  year = {2026},
  note = {\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Artin-twists-and-the-equivariant-Birch-and-Swinnerton-Dyer-conjecture-December-25-2026/paper.pdf}{Family 387, paper VIII, revision \texttt{0364b3e06d1c}}}
}

@misc{TateP,
  author = {{OpenAI}},
  title = {The {Tate} conjecture for divisors in positive characteristic},
  howpublished = {OpenAI Math Release, preprint, December 19},
  year = {2026},
  note = {\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-Tate-conjecture-for-divisors-in-positive-characteristic-December-19-2026/paper.pdf}{Family 386, revision \texttt{0364b3e06d1c}}}
}

@misc{ZP,
  author = {{OpenAI}},
  title = {Effective {Zilber--Pink} for mixed {Shimura} varieties},
  howpublished = {OpenAI Math Release, preprint, December 11},
  year = {2026},
  note = {\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026/paper.pdf}{Revision \texttt{0364b3e06d1c}}}
}

@misc{GoelMT,
  author = {Dave Goel},
  title = {The {Mumford--Tate} conjecture holds at the prime 2 for mixed motives},
  howpublished = {Preprint, \href{https://hexagonmath.org/pdf/2612.04102v1}{Hexagon 2612.04102v1}},
  year = {2026}
}

@misc{GoelP,
  author = {Dave Goel},
  title = {The {Birch--Swinnerton-Dyer} rank conjecture holds; {Tate--Shafarevich} groups are finite across finitely generated positive-characteristic fields},
  howpublished = {Preprint, \href{https://hexagonmath.org/pdf/2612.05102v2}{Hexagon 2612.05102v2}},
  year = {2026}
}

@misc{Kosters,
  author = {Michiel Kosters},
  title = {The {Tate} conjecture for divisors, {Brauer} finiteness, and effective {Brauer--Manin} obstructions from {Mumford--Tate} comparison},
  howpublished = {Preprint, \href{https://hexagonmath.org/pdf/2612.07606v2}{Hexagon 2612.07606v2}},
  year = {2026}
}

@misc{EKQ,
  author = {Veronika Ertl and Timo Keller and Yanshuai Qin},
  title = {Comparison of different {Tate} conjectures},
  howpublished = {\href{https://arxiv.org/pdf/2012.01337v4}{arXiv:2012.01337v4}},
  year = {2025}
}

@misc{Kahn,
  author = {Bruno Kahn},
  title = {A motivic formula for the {$L$}-function of an abelian variety over a function field},
  howpublished = {\href{https://arxiv.org/pdf/1401.6847v3}{arXiv:1401.6847v3}},
  year = {2016}
}

@misc{HPW,
  author = {Marc Hindry and Am{\'i}lcar Pacheco and Rania Wazir},
  title = {Fibrations et conjecture de {Tate}},
  howpublished = {\href{https://arxiv.org/pdf/math/0311417v2}{arXiv:math/0311417v2}},
  year = {2004}
}

@misc{BMT,
  author = {Edward Bierstone and Pierre D. Milman and Michael Temkin},
  title = {{$\Q$}-universal desingularization},
  howpublished = {\href{https://arxiv.org/pdf/0905.3580v1}{arXiv:0905.3580v1}},
  year = {2009}
}

@article{Conrad,
  author = {Brian Conrad},
  title = {{Chow}'s {$K/k$}-image and {$K/k$}-trace, and the {Lang--N\'eron} theorem},
  journal = {Enseign. Math. (2)},
  volume = {52},
  year = {2006},
  pages = {37--108},
  note = {\href{https://math.stanford.edu/~conrad/papers/Kktrace.pdf}{Author's version}}
}

@article{WeilI,
  author = {Pierre Deligne},
  title = {{\href{https://www.numdam.org/item/PMIHES_1974__43__273_0.pdf}{La conjecture de {Weil}. {I}}}},
  journal = {Publ. Math. Inst. Hautes \'Etudes Sci.},
  volume = {43}, pages = {273--307}, year = {1974}
}

@article{WeilII,
  author = {Pierre Deligne},
  title = {{\href{https://www.numdam.org/item/PMIHES_1980__52__137_0.pdf}{La conjecture de {Weil}. {II}}}},
  journal = {Publ. Math. Inst. Hautes \'Etudes Sci.},
  volume = {52}, pages = {137--252}, year = {1980}
}

@misc{AV,
  author = {James S. Milne},
  title = {Abelian varieties},
  howpublished = {\href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{Course notes, version 2.0}},
  year = {2008}
}

@misc{EC,
  author = {James S. Milne},
  title = {Lectures on {\'e}tale cohomology},
  howpublished = {\href{https://www.jmilne.org/math/CourseNotes/LEC.pdf}{Course notes, version 2.21}},
  year = {2013}
}

@misc{PY,
  author = {Dipendra Prasad and C. S. Yogananda},
  title = {A report on {Artin}'s holomorphy conjecture},
  howpublished = {\href{https://www.math.iitb.ac.in/~dprasad/artin.pdf}{Survey, February 23}},
  year = {2007}
}

@misc{KKK,
  author = {Ikuya Kaneko and Koyama, {Shin-ya} and Nobushige Kurokawa},
  title = {Towards the deep {Riemann} hypothesis for {$\mathrm{GL}_n$}},
  howpublished = {\href{https://arxiv.org/pdf/2206.02612v3}{arXiv:2206.02612v3}},
  year = {2023}
}

@misc{CS,
  author = {Fran{\c c}ois Charles and Christian Schnell},
  title = {Notes on absolute {Hodge} classes},
  howpublished = {\href{https://arxiv.org/pdf/1101.3647v1}{arXiv:1101.3647v1}},
  year = {2011}
}

@misc{Kleiman,
  author = {Steven L. Kleiman},
  title = {The {Picard} scheme},
  howpublished = {\href{https://arxiv.org/pdf/math/0504020v1}{arXiv:math/0504020v1}},
  year = {2005}
}
